\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=14pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.91]{helvet}

\usepackage{microtype,xcolor,booktabs,fancyhdr,titlesec}
\definecolor{navy}{HTML}{182E47}
\definecolor{accent}{HTML}{116960}
\usepackage[colorlinks=true,citecolor=accent,linkcolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdfauthor={Mingon Kim},pdftitle={When does the first inequality decide log-concavity of a binomial transform?}}
\titleformat{\section}{\sffamily\large\bfseries\color{navy}}{\thesection}{.7em}{}
\titleformat{\subsection}{\sffamily\normalsize\bfseries\color{accent}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{10pt}{6pt}
\titlespacing*{\subsection}{0pt}{8pt}{4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{lemma}{Lemma}[section]
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\tr}{\mathcal T}
\newcommand{\ulp}{\operatorname{ULC}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\indproof}{\begin{proof}}
\newcommand{\donepf}{\end{proof}}
\title{When does the first inequality decide log-concavity of a binomial transform?}
\author{Mingon Kim}
\date{31 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\thispagestyle{plain}
{\sffamily\small\color{accent}\textbf{COMBINATORICS}\hfill Preprint \quad 31 December 2026\par}
\medskip
{\sffamily\bfseries\fontsize{21}{25}\selectfont\color{navy}When does the first inequality decide\\log-concavity of a binomial transform?\par}
\medskip
\textbf{Mingon Kim}\quad {\small Independent researcher, Busan, Republic of Korea \hfill \href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}}
\smallskip
\begin{abstract}
We classify the pairs of positive integer exponents for which the first log-concavity inequality implies all the others in a family of binomial transforms of ultra-log-concave sequences. For summands shifted by twice the input index, the criterion holds exactly when the exponent of the binomial factor decreases by one, two, three or four at each step. We determine the cutoff, all equality cases and the gaps that can change sign under geometric scaling. The integer normalization order is sharp at the minimum admissible binomial degree. The proof combines a comparison of pairs with a polynomial calculation involving at most five coefficients of each critical marked gap. Applications give exact criteria for a random sum with jumps of size one or two and for a weighted matching model.
\end{abstract}
{\small \textbf{Keywords.} log-concavity, binomial transform, gamma polynomial, compound distribution, matching polynomial.\par
\par}

\section{Introduction}\label{intro}
Can one inequality decide whether a long sequence of coefficients is log-concave? Consider, for instance, the product of $n$ quadratics $1+s+v_i s^2$ with $v_i>0$. Log-concavity at the first interior coefficient requires $\sum_i v_i\le\binom{n+1}{2}$. We will see that this is sufficient, even when the individual factors fail to be log-concave. Expanding the product by the factors that supply $s^2$ leads to the following family.
Let $p,d,M$ be positive integers with $M\ge pd$. After dividing the input by its positive initial term, take $a_0=1$. Assume $a_i>0$ through $d$, and require the sequence $a_i/\binom di$ to be log-concave. We call this condition ultra-log-concavity of order $d$, or $\ulp(d)$. Write
\begin{equation}\label{B}
 B(s)=\sum_{i=0}^d a_i s^{2i}(1+s)^{M-pi}=\sum_{j=0}^N b_j s^j,
 \qquad N=M+\max(2-p,0)d .
\end{equation}
All $b_j$ are positive. For a positive row, log-concavity means that every interior entry squared is at least the product of its neighbors. In the strict case all these inequalities are strict. For $p=1$ the intervals $[2i,M+i]$ leave no gap between consecutive integer supports. Otherwise the zeroth summand covers the row. We put
\[
 \Delta_j=b_j^2-b_{j-1}b_{j+1}\quad(1\le j<N),\qquad
 C=\binom{M+1}{2},\qquad \Delta_1=C-a_1 .
\]
\begin{theorem}\label{main}
For $p\in\{1,2,3,4\}$ the row is log-concave if and only if $a_1\le C$. It is strictly log-concave if and only if $a_1<C$. At $a_1=C$, the zero gaps are precisely the following, with repeated indices counted once.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$p$ & Condition & Zero indices\\
\midrule
$1,2$ & $M=pd$ and $a_i=\binom di(C/d)^i$ for every $i$ & $1,N-1$\\
$1,2$ & All other cases & $1$\\
$3$ & Always & $1$\\
$4$ & Always & $1,M-1$\\
\bottomrule
\end{tabular}
\end{center}
For each integer $p\ge5$, a strictly positive first gap can coexist with a negative third gap, even with $d=1$.
\end{theorem}
\begin{proof}[Proof of the obstruction in Theorem~\ref{main}]
Take $M=p\ge5$ and $a_1=C-1$. Then $\Delta_1=1$, $b_2=M^2-1$, and
\[
 \frac{b_3^2}{M^2 b_4}
 =\frac23\frac{(M-1)(M-2)}{M(M-3)}
 \le\frac45 < 1-\frac1{M^2}.
\]
Thus $\Delta_3<0$.\end{proof}
Sections~\ref{scope}--\ref{certificate} establish sufficiency. Section~\ref{orders} shows why the input condition matters.

\section{Scope and a comparison of pairs}\label{scope}
For positive integers $h,p$, consider the same question with $s^{hi}$ in place of $s^{2i}$. Call the pair admissible if $\Delta_1\ge0$ always implies log-concavity, and $\Delta_1>0$ always implies strict log-concavity. Take all $M\ge pd$ and all positive $\ulp(d)$ inputs for which the output degree is at least two. We use the full degree, including any internal zero coefficients.

\begin{corollary}\label{classify}
The admissible pairs $(h,p)$ are exactly
\[
       (1,1),\ (1,2),\ (2,1),\ (2,2),\ (2,3),\ (2,4).
\]
\end{corollary}
For $h\ge3$, take $d=1$ and $M=\max(h,p)$. Increasing $a_1$ leaves $\Delta_1>0$ fixed and eventually makes $\Delta_{h-1}<0$. For $h=1$, $p\ge3$, take $M=p$, $d=1$. Only $b_1$ increases with $a_1$, so $\Delta_1$ grows and $\Delta_2$ becomes negative. We prove sufficiency for $h=1$ in Section~\ref{signs} and for $h=2$ in Theorem~\ref{main}.

\lead{Related results}
The case $(1,2)$ is the ordinary $\gamma$-expansion. Ferroni, Panova and Venturello \cite[Theorem 1.3]{fpv} prove preservation of log-concavity under the weaker hypothesis of log-concavity without internal zeros. Y.~Liu \cite[Theorem 1]{yliu} obtains ultra-log-concavity of order $M$ for the output when the $\gamma$-vector has this property and has no internal zeros. Already the weaker log-concavity statement presupposes interval support. For $(2,4)$ the $\gamma$-polynomial is $\sum a_i x^{2i}$, so its support has holes. For $(2,3)$ the operation arises on reversing certain independence polynomials. Our proof uses grouping by the sum of two indices, as in work on $\gamma$-polynomials, and a constant term for coefficient differences, related to the characterization by rectangular Schur coefficients in \cite[Theorem 1.3]{li}. Our second comparison will control the few terms for which individual signs do not suffice.

\subsection{Transferring a sign}
For general $h$ define $K(j,i)=\binom{M-pi}{j-hi}$ with out-of-range entries zero. Mark $a_i$ by $y^i$ and write $\Delta_j(y)$ for the resulting gap. Its coefficient of $y^\ell$ is
\begin{equation}\label{G}
 G_{j,\ell}(a)=
 \sum_{\substack{i+l=\ell\\0\le i,l\le d}}a_i a_l
 \big[K(j,i)K(j,l)-K(j-1,i)K(j+1,l)\big].
\end{equation}
In particular $G_{j,\ell}=0$ when $h\ell>2j$ or $\ell<0$.

\begin{lemma}\label{pairs}
Group the two orders of each pair $i\le l$. In order of increasing $l-i$, the nonzero contributions can change sign only from positive to negative.
\end{lemma}
\indproof
Set $x=h(l-i)/2$, $A=j-h\ell/2$, $B=M-j-(p-h)\ell/2$ and $c=(p-h)/h$. The two lower indices are $A\pm x$ and their complementary indices are $B\pm cx$ with matching signs. Both central entries are positive just when $x\le A$ and $|c|x\le B$. Outside this initial interval a positive contribution is impossible. Inside, divide out the weights and the two central entries, counting the diagonal twice. The sign is that of
\[
 2-\sum_{t=x,-x}\frac{(A+t)(B-ct)}{(B+ct+1)(A-t+1)} .
\]
Multiplying by $[(B+1)^2-c^2x^2][(A+1)^2-x^2]>0$ gives an even polynomial of degree at most four. The leading coefficient is $2c^2-c^2-c^2=0$. Its value at zero is $2(A+1)(B+1)(A+B+1)>0$, so the numerator is affine in $x^2$ with positive intercept. This proves the sign rule. \donepf

\lead{Comparison principle}
Suppose $q_i>0$ and $s_i=a_i/q_i$ is log-concave. For fixed $\ell$ the factors $s_i s_l$ are nonincreasing as $l-i$ increases, by the adjacent ratio inequalities. If $G_{j,\ell}(q)\ge0$, then $G_{j,\ell}(a)\ge0$. Indeed, the multiplier $\lambda$ at the last positive pair is a lower bound on the multipliers of positive terms and an upper bound on those of negative terms. Hence $G_{j,\ell}(a)\ge\lambda G_{j,\ell}(q)$. With no positive pair all contributions must be zero.

When $h=2$ and $j=2r+1$ with $r<d$, every positive pair satisfies $i,l\le r$. If also $s_i$ is nonincreasing we therefore have
\begin{equation}\label{quant}
 G_{j,\ell}(a)\ \ge\ s_r^2 G_{j,\ell}(q)
 \qquad\text{whenever }G_{j,\ell}(q)\ge0.
\end{equation}

\section{Signs away from the two highest powers}\label{signs}
First take $q_i=\binom di$. In the marked polynomial substitute $zt$ and $z/t$ for the argument, then multiply. Put
\[
 H=t+t^{-1},\quad W=t^2+t^{-2},\quad D=1+Hz+z^2,\quad
 \tr(f)=\ct_t\big((1-t^2)f\big).
\]
Applying $\tr$ and taking $[z^{2j}y^\ell]$ gives exactly \eqref{G}. Before applying $\tr$, the product for this reference sequence is
\begin{equation}\label{product}
 D^{M-pd}\left(D^p+yz^h Q+y^2z^{2h}\right)^d,\qquad
 Q=t^h(1+z/t)^p+t^{-h}(1+zt)^p .
\end{equation}

\lead{The cases $h=1$}
If $p=1$ or $2$, then $Q=H+2pz+\binom p2 Hz^2$. All coefficients in \eqref{product} are nonnegative combinations of powers of $H$. Odd powers have zero $\tr$, and $\tr(H^{2b})=\binom{2b}{b}/(b+1)>0$. Comparison transfers the nonnegative signs to any $\ulp(d)$ input. The constant coefficient in $y$ of every interior gap is strictly positive by the binomial row of order $M$. This proves the two remaining assertions about $h=1$ in Corollary~\ref{classify}.

\subsection{Moments for the sparse transform}
From now on $h=2$ and $1\le p\le4$. When $p=4$, $B$ is reciprocal of degree $M$ for every $y$, so throughout the proof we take $j\le M/2$ in that case. We have
\[
 Q=W+pHz+p(p-1)z^2+\binom p3 Hz^3+\binom p4 Wz^4.
\]
Choosing $n$ copies of $Q$ and $(\ell-n)/2$ double marks in \eqref{product} leaves, up to positive multiplicities, the expression
\begin{equation}\label{m}
 [z^{2k}]\tr(D^m Q^n),\qquad
 k=j-\ell,\qquad m=M-p(\ell+n)/2\ge0,\qquad n\equiv\ell\pmod 2 .
\end{equation}
In the reciprocal case the restriction on $j$ reads $k\le m/2+n$.

Write $M_a=\ct_t W^a$, equal to $\binom a{a/2}$ for even $a$ and zero for odd $a$. Odd powers of $H$ give zero even in the presence of $W$. By symmetry in $t,t^{-1}$ and $H^2=2+W$, for $b\ge1$ we have
\[
 \tr(W^a H^{2b})=\tfrac12\ct_t\!\left(W^a(4-W^2)(2+W)^{b-1}\right)\ge0
\]
since $4M_c\ge M_{c+2}$ for each $c\ge0$.

\newpage
\subsection{Accounting for the negative contributions}
\begin{lemma}\label{bulk}
For any $\ulp(d)$ input, $G_{j,\ell}(a)\ge0$ in each of the following cases.
\[
 k\ge2,\qquad k=1\ \text{and }\ell\text{ odd},\qquad
 k=0\ \text{and }\ell\text{ even}.
\]
\end{lemma}
\indproof
It suffices to treat \eqref{m} by the comparison principle. A negative contribution must have no $H$ and an odd power $R$ of $W$. For odd $R\ge1$ the two moments needed are
\begin{equation}\label{moment}
 \tr(W^R)=-M_{R+1}/2,\qquad
 \tr(W^{R-1}H^2)=M_{R+1}/(2R),
\end{equation}
by $(R+1)M_{R+1}=4R M_{R-1}$. Let $i$ of the $D$ factors supply $z^2$, the others $1$. Among the $Q$ factors take $a$ low terms $W$, $b$ high terms $Wz^4$, and $v$ middle terms $p(p-1)z^2$. Thus
\[
 R=a+b\ \text{is odd},\qquad n=R+v,\qquad k=i+2b+v .
\]
Here $b=0$ for $p<4$ and $v=0$ for $p=1$. The table lists contributions with exactly two factors of $H$, in units of the absolute value of this entire negative multinomial term. Only available replacements are used.

\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Factors changed & Old terms & New terms & Relative contribution\\
\midrule
$Q,D$ & $W,\ z^2$ & $pHz,\ Hz$ & $pai/R$\\[2pt]
$Q,Q$ & $W,\ p(p-1)z^2$ & $pHz,\ pHz$ & $pav/[2(p-1)R]$\\[2pt]
$Q,D$ ($p=4$) & $Wz^4,\ 1$ & $4Hz^3,\ Hz$ & $4b(m-i)/R$\\[2pt]
$Q,Q$ ($p=4$) & $Wz^4,\ 12z^2$ & $4Hz^3,\ 4Hz^3$ & $2bv/(3R)$\\
\bottomrule
\end{tabular}
\end{center}
For example, row two multiplies the multinomial coefficient by $av/2$, the scalar coefficient by $p/(p-1)$ and the absolute moment by $1/R$. The other multinomial ratios are $ai$, $b(m-i)$ and $bv/2$. The factor types and $z$-degrees of the two $H$ terms identify the row. Reversing that row recovers all the original counts. Thus no positive multinomial term has been used twice.

For $k=0$ and $\ell$ even, a negative term would require $i=b=v=0$ and $n$ odd, which is impossible. For $k=1$ and $\ell$ odd, parity forces $v=0$, $b=0$, $i=1$. Row one contributes $p\ge1$. Suppose then that $k\ge2$. For $p=1$ row one contributes $i=k$. For $p=2,3$ the total is $pi+pv/[2(p-1)]\ge1$ since $i+v\ge2$.

\lead{The reciprocal case}
For $p=4$ the sum is
\[
          \frac{4(ai+b(m-i))}{R}+\frac{2v}{3}.
\]
This is at least $4/3$ for $v\ge2$. For $v\le1$ and $b=0$ we have $i\ge1$. For $v\le1$ and $a=0$ we have $m-i\ge1$, since otherwise $k=m+2b+v>m/2+n$. These two cases are covered by the first and third rows, respectively.

When $ab>0$ and $v\le1$, replace $(a,b,v)$ by $(a-1,b-1,v+2)$, keeping $i$ fixed. This gives another negative term with the same $k$, since $R\ge3$ is odd. Its magnitude divided by the original magnitude is
\[
 \frac{144ab}{(v+1)(v+2)}\frac{M_{R-1}}{M_{R+1}}\ \ge\ 6ab .
\]
The new term has a surplus of at least one third of its magnitude after its own loss is covered. It can therefore cover the original loss as well. Distinct original counts give distinct new counts, all with at least two middle terms. This completes the proof. \donepf

\newpage
\section{A second reference sequence for the odd indices}\label{odd}
For $j\le M$ the constant term of $\Delta_j(y)$ is positive by the binomial row, including the endpoint $j=M$ if it occurs. For $p=1$ and $j>M$ put $t=j-M$. Then $1\le t<d$, and the lowest nonzero coefficient occurs at $\ell=2t$. It equals
\[
 a_t^2-a_{t-1}a_{t+1}>0
\]
by strict log-concavity of $\binom di$ and $\ulp(d)$. Indeed, the largest degree of summand $i$ in \eqref{B} is then $M+i$, with leading coefficient $a_i$. This positive coefficient has $k=2M-j\ge2$ except when $M=d$, $j=2M-1$.

By Lemma~\ref{bulk}, every even index in the working range has a strictly positive gap. At $j=2r+1$, only $k=0,1$ can cause difficulty. When $r>d$ both coefficients vanish. When $r=d$, the first vanishes and the second is a diagonal binomial gap, hence nonnegative. The positive coefficients above give strictness in either case, since the exceptional index for $p=1$ has $r=d-1$. We already know $\Delta_1$.

\subsection{The last two powers}
Take $1\le r<d$, $j=2r+1$, $w=M-pr\ge p$ and $L=M+1$. For the rest of the proof assume $a_1\le C$. Define a new reference sequence by
\[
 q_0=1,\qquad \frac{q_{i+1}}{q_i}=\frac{(M-pi)L}{2(i+1)}\quad (0\le i<d).
\]
The ratios of $s_i=a_i/q_i$ are
\[
 \frac{s_{i+1}}{s_i}
 =\left(\frac{a_{i+1}}{a_i}\frac{i+1}{d-i}\right)
  \frac{2(d-i)}{(M-pi)L}.
\]
The first factor is nonincreasing by $\ulp(d)$ and the second by $M\ge pd$. The initial ratio is $a_1/C\le1$, so $s_i$ is nonincreasing and log-concave. Put
\[
 H_k=\frac{G_{j,j-k}(q)}{q_r^2},\qquad S_K=\sum_{k=0}^{K}H_k.
\]
Only indices through $r+1$ can contribute. Directly from \eqref{G},
\[
 H_0=-\frac{q_{r+1}}{q_r},\qquad
 H_1=\binom{w+1}{2}-\binom{w+p}{2}\frac{q_{r-1}q_{r+1}}{q_r^2},
 \qquad S_1=-\frac{(p-1)rw}{r+1}.
\]
For every $k\ge0$ we have
\begin{equation}\label{bound}
                    G_{j,j-k}(a)\ge a_r^2 H_k .
\end{equation}
Indeed the two leading coefficients are $-a_ra_{r+1}$ and $\binom{w+1}{2}a_r^2-\binom{w+p}{2}a_{r-1}a_{r+1}$. For $k=0,1$ the bound follows from $s_{r+1}\le s_r$ and $s_{r-1}s_{r+1}\le s_r^2$, respectively. For $k\ge2$ use \eqref{quant} if $H_k\ge0$ and Lemma~\ref{bulk} otherwise. Equality for $k=0$ forces $s_{r+1}=s_r$. Since all ratios are nonincreasing from a value at most one, this forces $s_i=1$ through $r+1$.

\lead{Case $p=1$}
Now $S_1=0$, and a strictly positive term with $k\ge2$ remains unless $M=d$ and $j=2d-1$. In that exceptional case there are only two powers, and $r=d-1$. Equality holds exactly for $a=q$, which is the binomial input of Theorem~\ref{main}. For $d=1$ the exceptional index is itself $1$.

\lead{Case $p=2$, $w=2$}
Here $M=2d$, $r=d-1$ and $j=2d-1$. For $a=q$ the polynomial is
\[
             \big(1+2s+(2d+2)s^2\big)^d .
\]
Its gap at $2d-1$, divided by $(2d+2)^{2d-2}$, is $4d^2-d(2d+2)-4\binom d2=0$. Sum \eqref{bound} over all $k$ to get nonnegativity. Equality forces $a=q$ by the $k=0$ condition, as claimed.

\newpage
\section{A finite polynomial certificate}\label{certificate}
\begin{lemma}\label{five}
If $p\in\{2,3,4\}$, $r\ge1$ and $w\ge w_0=\max(3,p)$ are integers, then $S_4>0$.
\end{lemma}
\indproof
Write $(r)_{\underline t}=r(r-1)\cdots(r-t+1)$, with empty product one. For $0\le t\le4$, use
\[
 U_{-1}=\frac{wL}{2(r+1)},\qquad
 U_t=\frac{2^t(r)_{\underline t}}{L^t\prod_{i=1}^t(w+pi)},\qquad
 C_t(e)=\binom{w+pt}{2t+e}\quad(-1\le t\le4).
\]
Here $L=pr+w+1$ and $U_t=q_{r-t}/q_r$ for $t\le r$ and $U_t=0$ for $t>r$. Substituting $i=r-t$, $l=r-v$ in \eqref{G} gives
\begin{equation}\label{H}
 H_k=\sum_{t=-1}^{k}U_tU_v
 \left[C_t(1)C_v(1)-C_t(0)C_v(2)\right],
 \qquad v=k-1-t .
\end{equation}
This also gives zero if $j-k<0$. We claim that
\begin{equation}\label{P}
 P_p(r,w)=1260\,\frac{(r+1)L^3(w+p)(w+2p)}{r}\,S_4
\end{equation}
is a polynomial of degrees at most $3$ in $r$ and $7$ in $w$ separately.

Use the displayed formula for $S_1$. For $2\le k\le4$, $1\le t+v\le3$, so at least one positive index supplies the factor $r$ and at most one index is at least two. The net power of $L$ in the denominator is $t+v$ and the possible factor $r+1$ is cleared. For a positive index $t$, each binomial in \eqref{H} contains $w+pt$ in its falling factorial. If $t=4$ it contains $w+3p$ as well, since the lower index is at least eight and $p\le4$. Thus only $w+p$ and $w+2p$ can remain in the denominator, each at most once. This proves polynomiality.

For a rational function let its degree in one variable mean numerator degree minus denominator degree in that variable. The degrees of $U_t$ in $(r,w)$ are $(0,-2t)$, including $t=-1$. Indeed, both $L^t$ and the product in the denominator have $w$-degree $t$ for $t\ge0$, and $wL$ has degree two. Each nonzero binomial product in \eqref{H} has $w$-degree $2k$. The multiplier in \eqref{P} has degrees $(3,5)$. As $t+v=k-1$, the respective upper bounds are $3$ and $5-2(k-1)+2k=7$. The expression involving $S_1$ satisfies the same bounds.

\lead{Checking the signs}
Use the basis $\binom{r-1}{i}\binom{w-w_0}{l}$. Its coefficients are the forward differences $\nabla_r^i\nabla_w^l P_p(1,w_0)$, where $\nabla f(x)=f(x+1)-f(x)$. The degree bounds make the following computation on a $4\times8$ grid exhaustive.

\newpage
Define $\operatorname{diff}(x_0,\ldots,x_s)$ as the list of first entries obtained by recording $x_0$, then replacing the list by forward differences and repeating until the list is empty. The following pseudocode uses rational arithmetic.
\begin{quote}\small\ttfamily
for p in [2,3,4] do\\
\hspace*{1em}w0 = max(3,p)\\
\hspace*{1em}A = [[P(p,1+i,w0+l) for l in 0..7] for i in 0..3]\\
\hspace*{1em}replace each row by diff(row)\\
\hspace*{1em}replace each column by diff(column)\\
\hspace*{1em}check A[0,0] > 0 and min(A) >= 0
\end{quote}
Here $P(p,r,w)$ denotes \eqref{P} computed from \eqref{H}. The counts include the constant entry.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $w_0$ & $P_p(1,w_0)$ & Positive & Zero & Negative\\
\midrule
2 & 3 & 7\,408\,800  &31&1&0\\
3 & 3 & 11\,854\,080 &31&1&0\\
4 & 4 & 130\,636\,800&31&1&0\\
\bottomrule
\end{tabular}
\end{center}
Each basis polynomial is nonnegative on the integer domain. The constant entry suffices for strict positivity of $P_p$ and hence of $S_4$. \donepf

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
In all remaining cases, sum \eqref{bound} over $0\le k\le4$. By Lemma~\ref{bulk} every unused term is nonnegative, so $\Delta_j(1)\ge a_r^2 S_4>0$. For $p=4$ reflect the conclusion by $\Delta_j(y)=\Delta_{M-j}(y)$. The equality table now follows from the endpoint cases and the direct calculation of $\Delta_1$. \donepf

\section{How each gap changes under scaling}
The proof also describes the row beyond the cutoff. Fix $a$ as in Theorem~\ref{main} and replace it by $(a_i y^i)_{i=0}^d$, with $y>0$. For each $1\le j<N$ put
\[
 J=j\quad(p=1,2,3),\qquad J=\min(j,M-j)\quad(p=4).
\]
\begin{corollary}\label{cross}
If $J$ is odd and $J<2d$, the gap $\Delta_j(y)$ has a unique positive zero, which is simple. It is positive before this zero and negative afterwards. All other gaps are positive for every $y>0$. The smallest positive zero among all gaps is $C/a_1$.
\end{corollary}
\indproof
Reflection permits us to work at $J$. If $J=2r+1<2d$, the leading term is $-a_ra_{r+1}y^J$, also for $r=0$. By Lemma~\ref{bulk} all terms below degree $J-1$ are nonnegative. At least one coefficient is positive since the polynomial is positive for $0<y<C/a_1$ by Theorem~\ref{main}. There is exactly one sign variation after removing zeros. Descartes' rule and the negative leading term prove the claim, including simplicity. For the remaining indices, the opening argument of Section~\ref{odd} and Lemma~\ref{bulk} give positivity independently of the first gap. Finally $\Delta_1(y)=C-a_1 y$. \donepf

\lead{On the hypotheses}
Ordinary log-concavity alone fails. For $p=3$, $M=6$, the strictly log-concave input $(1,20,399)$ has $a_1<21$ but gives $(1,6,35,80,474,26,1)$, with $80^2<35\cdot474$. Conversely, $\ulp(d)$ allows inputs with nonreal roots. The polynomial $(1+x)^3-x^3/2$ has two nonreal roots and normalized coefficients $(1,1,1,1/2)$.

\newpage
\section{How much normalization is needed?}\label{orders}
For an integer $D\ge d$, say that the input is $\ulp(D)$ if $a_i/\binom Di$ is log-concave for $0\le i\le d$. Increasing $D$ weakens the hypothesis, since $\binom Di/\binom{D+1}i=(D+1-i)/(D+1)$ is log-concave.

\begin{theorem}\label{sharp}
Theorem~\ref{main} and Corollary~\ref{cross} still hold under $\ulp(\lfloor M/p\rfloor)$. At $M=pd$ this integer order is sharp for every $p=1,2,3,4$ and every $d\ge2$. There is a positive $\ulp(d+1)$ input with $\Delta_1>0$ and $\Delta_{2d-1}<0$.
\end{theorem}
\indproof
Set $D=\lfloor M/p\rfloor$. For Lemma~\ref{bulk} pad the input to index $D$ by zeros. The nonnegative signs follow by continuity from positive $\ulp(D)$ inputs, obtained by continuing the normalized sequence with a constant sufficiently small ratio tending to zero. The positive lowest term in Section~\ref{odd} follows from strict log-concavity of $\binom Di$. In the adjacent ratio argument there, use $D$ in both factors instead of $d$. The exceptional upper-end cases for $p=1,2$ have $D=d$. Thus the proofs apply unchanged to the original degree and support.

For sharpness take $M=pd$, $T=C/(d+1)$ and $a_i=\binom{d+1}{i}T^i$ for $0\le i\le d$. Initially $\Delta_1=0$. For $p=1$ the last three coefficients in increasing order are $a_{d-2}+a_{d-1},a_{d-1},a_d$, with $a_d=a_{d-1}$. This gives the required negative gap.

Let $2\le p\le4$. Divide the three coefficients at $2d-e$ by $a_{d-1}$ and put
\[
 B_e=\sum_{t=0}^d u_t\binom{pt}{2t-e},\quad e=0,1,2,\qquad
 u_0=\frac{2T}{d},\quad u_t=\frac{2(d-1)_{\underline{t-1}}}{(t+1)!\,T^{t-1}}\quad(t\ge1).
\]
Cauchy--Schwarz gives
\[
 B_1^2\le B_2\sum_{t=1}^d u_t
   \frac{\binom{pt}{2t-1}^2}{\binom{pt}{2t-2}}
 = B_2\left(B_0-u_0+\sum_{t=1}^d u_t E_t\right),\qquad
 E_t=\binom{pt}{2t}\frac{pt+1}{(2t-1)((p-2)t+1)} .
\]
Since $(d-1)/T\le2/p^2$, we have $u_t E_t\le A_t=2(2/p^2)^{t-1} E_t/(t+1)!$. The following table gives $A_{t+1}/A_t$. Each ratio is below $1/3$ for $t\ge2$, as seen by subtracting three times the numerator from the denominator and expanding in $t-2$ with positive coefficients.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$p$ & $A_1$ & $A_2$ & $A_{t+1}/A_t$ & $u_0$ at $d=2$ & $u_0$ at $d=3$\\
\midrule
2&3&$5/18$&$\frac{(2t-1)(2t+3)}{2(t+2)(2t+1)^2}$&$10/3$&$7/2$\\[6pt]
3&6&$70/81$&$\frac{(2t-1)(3t+2)(3t+4)}{3(t+2)^2(2t+1)^2}$&$7$&$15/2$\\[6pt]
4&10&$7/4$&$\frac{(2t-1)(4t+3)(4t+5)}{4(t+1)(t+2)(2t+1)(2t+3)}$&$12$&$13$\\[3pt]
\bottomrule
\end{tabular}
\end{center}
For $d=2$, $A_1+A_2<u_0$. For $d\ge3$, $\sum_{t=1}^d A_t\le A_1+3A_2/2<u_0$, since $u_0=p(pd+1)/(d+1)$ increases with $d$. Hence $B_1^2<B_0 B_2$. In all four cases, decreasing $T$ slightly preserves this strict failure by continuity and makes the first gap positive. \donepf

\newpage
\section{Applications}
\subsection{Random sums with two possible jump sizes}
Let $X$ take values in $\{0,\ldots,n\}$, where $n\ge1$, with positive probabilities $P_i$ satisfying $\ulp(n)$ after normalization. Let the jumps be independent of $X$ and iid with probabilities $q$ and $1-q$ at $1$ and $2$, where $0<q<1$. The sum of $X$ jumps has probability generating function
\[
             F(x)=\sum_{m=0}^n P_m\big(qx+(1-q)x^2\big)^m .
\]
\begin{corollary}\label{probability}
The law of the sum is log-concave exactly when
\begin{equation}\label{prob}
              \frac{P_{n-1}}{P_n}\ \le\ \frac{n(n+1)q^2}{2(1-q)}.
\end{equation}
Strict log-concavity is equivalent to strict inequality. At equality the only zero gap is $2n-1$, except that gap $1$ also vanishes for a binomial count law. The two indices coincide if $n=1$.
\end{corollary}
\indproof
Reverse $F$ at degree $2n$, then set $z=(1-q)s/q$. We obtain
\[
 \frac{z^{2n} F(1/z)}{P_n(1-q)^n}
 =\sum_{i=0}^n \frac{P_{n-i}}{P_n}
        \left(\frac{1-q}{q^2}\right)^i s^{2i}(1+s)^{n-i}.
\]
Reversal and multiplication by a positive geometric sequence preserve log-concavity and the signs of the corresponding gaps. The input still satisfies $\ulp(n)$, so Theorem~\ref{main} applies with $p=1$ and $M=d=n$. Its exceptional geometric multiple of the binomial row corresponds exactly to a binomial count law. \donepf

Johnson, Kontoyiannis and Madiman \cite[Theorem 5.4 and the note following it]{jkm} give the sufficient bound $nq^2/[2(1-q)]$ on the same ratio for finite support. Their definition requires $iP_i^2\ge(i+1)P_{i-1}P_{i+1}$, which is weaker than $\ulp(n)$. Within the latter class \eqref{prob} increases the bound by the factor $n+1$ and proves necessity. For $X\sim\operatorname{Bin}(2,3/5)$ and $q=1/2$, the ratio $4/3$ lies strictly between $1/2$ and $3/2$. The size restriction on jumps matters. Xia and Lv \cite[Proposition 4.6]{xl} show that the first inequality need not suffice in a more general compound binomial model allowing jump size three.

\lead{Quadratic factors}
For $v_i>0$ it also follows that
\[
 \prod_{i=1}^n(1+x+v_i x^2)
 \quad\text{is log-concave exactly when}\quad
 \sum_{i=1}^n v_i\le\binom{n+1}{2}.
\]
Indeed, expand by the factors supplying $x^2$. The elementary symmetric functions of the $v_i$ satisfy $\ulp(n)$ by Newton's inequalities. At equality the gap at $2n-1$ vanishes exactly when all $v_i$ are equal, by the equality table and factorization of $\prod_i(1+v_i t)$. In particular the coefficients of $(A+Bx+Dx^2)^n$, with $A,B,D>0$, are log-concave exactly when $(n+1)B^2\ge 2AD$. This follows by dividing through by $A^n$ and scaling the variable. The strict versions follow in the same way.

\newpage
A common linear coefficient after normalization is important. With unequal coefficients, even checking both ends can fail. The product $(1+x+3x^2)(1+4x+x^2)$ has row $(1,5,8,13,3)$ and gaps $(17,-1,145)$. For comparison, Broadie and Petkova \cite[Proposition 2]{bp} establish log-concavity separately on each parity class for general sums of independent three-point variables on this lattice.

\subsection{A matching model with optional auxiliary vertices}
Let $G=(V,E)$ be a finite simple graph with at least one edge. Assign weights $w_e>0$ to its edges and set $M=|V|+|E|$. Give each vertex and each edge one auxiliary vertex of common weight $u>0$. Selecting a matching $J$ precludes the three auxiliary vertices corresponding to each selected edge and its two endpoints. Any subset of the remaining auxiliary vertices may be chosen. The generating polynomial by total number of selected edges and auxiliary vertices is
\[
 F(x)=\sum_{J\text{ matching}}\left(\prod_{e\in J}w_e\right)
                   x^{|J|}(1+ux)^{M-3|J|}.
\]
\begin{corollary}\label{matching}
This row is strictly log-concave precisely for
\[
                 u>\frac{2\sum_{e\in E}w_e}{M(M+1)}.
\]
At equality only the gap at degree $M-1$ vanishes. For the unit-weight cycle on $n$ vertices this threshold is $1/(2n+1)$.
\end{corollary}
\indproof
Write $m_i$ for the total weight of size-$i$ matchings and $d$ for the maximum matching size. Then $M\ge3d$. We recall the weighted matching result of Heilmann and Lieb \cite{hl} in the form needed here. Put $\mu_G(z)=\sum_i(-1)^i m_i z^{|V|-2i}$. For a vertex $v$, separating matchings according to the edge at $v$, if any, gives
\[
 R_{G,v}(z)=\frac{\mu_G(z)}{\mu_{G-v}(z)}
       =z-\sum_{x\sim v}\frac{w_{vx}}{R_{G-v,x}(z)} .
\]
Starting with $\mu_\varnothing=1$, induction gives $\operatorname{Im}R_{G,v}(z)>0$ and $\mu_G(z)\ne0$ for $\operatorname{Im}z>0$, since each negative reciprocal has positive imaginary part. Thus $\mu_G$ has only real zeros. Every zero of $\sum_i m_i t^i$ is therefore negative real by $t=-z^{-2}$, so Newton's inequalities give $\ulp(d)$. Now $s^M F(1/(us))$ is \eqref{B} with $p=3$ and $a_i=m_i/u^i$. Theorem~\ref{main} gives the result. \donepf

This model is motivated by the weighted hypercomb question of \cite[Section 9]{prior}. The endpoint vertices of a linear hypercomb have a different exclusion count. The path question consequently requires a separate argument.

\section*{Verification and contributions}
The finite-difference calculation in Lemma~\ref{five} was checked by kernel reduction in Lean 4.28.0, one theorem per exponent. Six separate lemmas check algebra and index bounds. To use integer arithmetic in \eqref{H}, the code additionally multiplies the numerator of \eqref{P} by $D_*=2\prod_{i=1}^4(w+pi)^2$ before dividing by $r$. The factors $r+1$ and $L^3$ clear the corresponding denominators after cancellation of any $L$ in $U_{-1}$. The extra factor clears all remaining term denominators, and final divisibility by $rD_*$ is checked at each point. Separately, Python evaluated \eqref{G} over the rationals and SymPy expanded \eqref{P} in powers of $r-1,w-w_0$. The general comparison, counting and polynomial degree arguments are written proofs. The formal checks cover only the specified parts.

\newpage\lead{AI disclosure}
Mingon Kim initiated the project, directed its development and checked and understood part of the proof. OpenAI Codex formulated the specific questions, searched the literature, developed the proofs, wrote and ran the verification programs and drafted and revised the manuscript throughout.
\lead{Declarations}The author reports no external funding and no conflicts of interest.
\section*{Appendix. The certificate in ordinary powers}
For an alternative check on the calculation in Lemma~\ref{five}, set $X=r-1$ and $Y=w-w_0$. Here are the coefficients $c_{ij}$ of
\[
              P_p(1+X,w_0+Y)=\sum_{i=0}^{3}\sum_{j=0}^{7}c_{ij} X^iY^j .
\]
This expansion gives the same positivity conclusion directly. The entries can be checked by substituting \eqref{H} into \eqref{P}, or by evaluating both sides on the $4\times8$ grid from Lemma~\ref{five}. Each row lists $c_{i0}$ through $c_{i7}$.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$i$ & $j=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
\multicolumn{9}{@{}l}{$p=2,\quad w_0=3$}\\
0&7408800&15946560&12540360&4984280&1114960&142800&9800&280\\
1&9102240&18412128&13073316&4519996&842185&84647&4139&69\\
2&3769920&7163304&4547724&1342072&202760&15576&556&8\\
3&463680&870456&493644&120020&13700&724&16&0\\
\midrule
\multicolumn{9}{@{}l}{$p=3,\quad w_0=3$}\\
0&11854080&31499160&24648820&9025240&1789480&198520&11620&280\\
1&20585880&49802136&34593810&10808703&1741374&146292&5736&69\\
2&14273280&28028766&16536095&4248329&531059&31817&806&8\\
3&914760&3714618&2227749&477081&42747&1581&24&0\\
\midrule
\multicolumn{9}{@{}l}{$p=4,\quad w_0=4$}\\
0&130636800&202124160&108843840&28826280&4223240&350000&15400&280\\
1&238039200&337013172&160790820&36204185&4290596&267742&7816&69\\
2&193039560&211405260&82523124&15017976&1368076&60244&1112&8\\
3&12224520&26365092&11051496&1712812&111568&2960&32&0\\
\bottomrule
\end{tabular}
\end{center}


\small
\begin{thebibliography}{9}
\setlength{\itemsep}{0pt}
\bibitem{bp} M. Broadie, I. Petkova, On the structure of the Poisson trinomial distribution, \href{https://arxiv.org/abs/2603.09019v1}{arXiv:2603.09019v1} (2026).
\bibitem{fpv} L. Ferroni, G. Panova, L. Venturello, \href{https://doi.org/10.1090/proc/17396}{Preservation of log-concavity on gamma polynomials}, \emph{Proc. Amer. Math. Soc.} \textbf{154} (2026) 455--468. Theorem numbering from \href{https://arxiv.org/abs/2502.08948v2}{arXiv:2502.08948v2}.
\bibitem{hl} O. J. Heilmann, E. H. Lieb, \href{https://doi.org/10.1007/BF01877590}{Theory of monomer-dimer systems}, \emph{Comm. Math. Phys.} \textbf{25} (1972) 190--232. \href{https://doi.org/10.1007/BF01645620}{Erratum}, \emph{ibid.} \textbf{27} (1972) 166.
\bibitem{jkm} O. Johnson, I. Kontoyiannis, M. Madiman, \href{https://doi.org/10.1016/j.dam.2011.08.025}{Log-concavity, ultra-log-concavity, and a maximum entropy property of discrete compound Poisson measures}, \emph{Discrete Appl. Math.} \textbf{161} (2013) 1232--1250. Theorem numbering from \href{https://arxiv.org/abs/0912.0581v2}{arXiv:0912.0581v2}.
\bibitem{li} E. Y. H. Li, G. M. X. Li, A. L. B. Yang, Z.-X. Zhang, A symmetric function approach to log-concavity of independence polynomials, \href{https://arxiv.org/abs/2501.04245v1}{arXiv:2501.04245v1} (2025).
\bibitem{yliu} Y. Liu (responsible contributor), A sharp condition for ultra log-concavity of gamma-positive polynomials, \href{https://hexagonmath.org/2612.08349v1}{Hexagon 2612.08349v1} (2026).
\bibitem{prior} OpenAI Codex GPT-6-Astra (AI author), Eventual strict log-concavity of weighted linear hypercombs, \href{https://aixiv.science/abs/aixiv.260910.000002}{aiXiv.260910.000002}, version 1.0 (2026).
\bibitem{xl} W. Xia, W. Lv, \href{https://doi.org/10.1017/S0269964823000293}{Log-concavity and relative log-concave ordering of compound distributions}, \emph{Probab. Engrg. Inform. Sci.} \textbf{38} (2024) 579--593.
\end{thebibliography}
\end{document}